\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\N}{\mathbb N}

\newcommand{\Sch}{\mathcal S}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\one}{\mathbf 1}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Prescribed spectra and isomorphism types]
  {Prescribed oscillating spectra\\
   and isomorphism types in {\large\boldmath $C[0,1]$}}
\author{Samir Hamad}
\address{Mathematisches Seminar, Christian-Albrechts-Universit\"at zu Kiel, Kiel, Germany}
\email{hamad@math.uni-kiel.de}
\date{November 24, 2026}
\hypersetup{
  pdftitle={Prescribed oscillating spectra and isomorphism types in C[0,1]},
  pdfauthor={Samir Hamad},
  pdfsubject={Oscillating spectra of subspaces of C([0,1])}
}

\begin{document}

\begin{abstract}
The oscillating spectrum of a closed subspace of $C[0,1]$ is the set
of points at which its unit ball fails to be equicontinuous. Given
nonempty $F_\sigma$ sets $A,B\subseteq[0,1]$, we prove that every
closed subspace with spectrum $A$ is nonisomorphic to every closed
subspace with spectrum $B$ if and only if one set is countable and
the other is nonmeager. We show that a countable spectrum forces the
dual to be separable, while a nonmeager spectrum forces the dual to
be nonseparable. For every uncountable meager $F_\sigma$ set $M$ and
every separable infinite-dimensional real Banach space $E$, we construct
an isomorphic copy of $E$ in $C[0,1]$ with spectrum $M$. We also show
that every nonempty $F_\sigma$ set admits an uncomplemented realization.

For a prescribed nonempty finite spectrum, we show that an
infinite-dimensional Banach space admits a realization precisely when
it embeds isomorphically into $c_0$. Using the Schreier
family, we construct a norm-one complemented subspace of $C[0,1]$
with compact countably infinite spectrum that does not embed
isomorphically into $c_0$. This example and the classification of
pairs answer Questions~4.3 and~4.9, respectively, of Enflo, Gurariy,
and Seoane-Sep\'ulveda.
\end{abstract}

\maketitle

\section{Introduction}

All Banach spaces are real. For a closed subspace $X\subset C([0,1])$,
write $B_X$ for its closed unit ball in the supremum norm. Given
$t\in[0,1]$ and $d>0$, let $I(t,d)=[0,1]\cap[t-d,t+d]$, and write
$\osc_A f=\sup_{s,u\in A}|f(s)-f(u)|$. The oscillating spectrum $\Omega(X)$
consists of the points where $B_X$ fails to be equicontinuous.
In terms of the oscillation function $\Gamma_X$, it is given by
\begin{equation}\label{eq:def}
\Gamma_X(t)=\inf_{d>0}\sup_{f\in B_X}\osc_{I(t,d)}f,
\qquad
\Omega(X)=\{t\in[0,1]:\Gamma_X(t)>0\}.
\end{equation}

Enflo, Gurariy, and Seoane-Sep\'ulveda introduced the oscillating
spectrum and asked when the spectra of two subspaces force the spaces
to be nonisomorphic \cite[Question~4.9]{EGS}. Xie showed that a
subset of $[0,1]$ occurs as a spectrum if and only if it is $F_\sigma$,
and that each such set admits a complemented realization
\cite[Theorems~1.1 and~1.2]{Xie}. For two nonempty spectra we prove
that nonisomorphism is forced exactly when one is countable and the
other nonmeager (Theorem~\ref{thm:spectra-forcing-nonisomorphism}).

A second question concerns the passage from finite to countable
spectra. Enflo, Gurariy, and Seoane-Sep\'ulveda proved that a subspace
with finite spectrum embeds isomorphically into $c_0$ and asked
whether countability suffices \cite[Theorem~4.2 and Question~4.3]{EGS}.
In Section~\ref{sec:countable} we prove the converse for prescribed
nonempty finite spectra. If $\Omega(X)$ is countable, every
infinite-dimensional closed subspace of $X$ contains a copy of $c_0$.
The Schreier example in Section~\ref{sec:schreier}
shows that countability alone does not imply embeddability into $c_0$,
even for the range of a norm-one projection.

Section~\ref{sec:realization} gives the prescribed isomorphic copies
and an uncomplemented realization of each nonempty $F_\sigma$ set,
answering Xie's follow-up \cite[Question~6.1]{Xie} to
Enflo, Gurariy, and Seoane-Sep\'ulveda's Question~4.8 \cite{EGS}.
Section~\ref{sec:pairs} completes the classification of pairs.

\section{Finite and countable spectra}\label{sec:countable}

We begin with the finite case, where embeddability into $c_0$
characterizes the spaces that admit a realization with a given spectrum.

\begin{theorem}\label{thm:prescribed-finite-oscillating-spectrum}
Let $X$ be an infinite-dimensional Banach space and let $M$ be a
nonempty finite subset of $[0,1]$. Then $X$ embeds isomorphically into
$c_0$ if and only if there is an isomorphic embedding
$T:X\to C([0,1])$ such that $\Omega(T(X))=M$.
If $X$ is a closed subspace of $c_0$ with the inherited norm, $T$
can be chosen to be an isometry.
\end{theorem}

\begin{proof}
Suppose first that $T:X\to C([0,1])$ is an isomorphic embedding with
$\Omega(T(X))=M$. Since $M$ is finite, the theorem of Enflo, Gurariy,
and Seoane-Sep\'ulveda \cite[Theorem~4.2, p.~620]{EGS} implies that
$T(X)$ embeds isomorphically into $c_0$. Composing with $T$ gives the
required embedding of $X$.

Conversely, let $J:X\to c_0$ be an isomorphic embedding and put $Z=J(X)$.
Write $M=\{t_1,\ldots,t_k\}$ and choose pairwise disjoint relative
neighborhoods $U_j$ of the $t_j$ in $[0,1]$. In each
$U_j\setminus\{t_j\}$ choose pairwise disjoint nondegenerate closed
intervals $I_{j,n}$, $n\geq 1$, such that
$\sup_{s\in I_{j,n}}|s-t_j|\to 0$ as $n\to\infty$.
Let $h_{j,n}$ be the tent function supported on $I_{j,n}$, equal to
zero at its endpoints and to one at its midpoint $q_{j,n}$, and affine
on each half.

For $z=(z_n)\in c_0$, define
\[
   Hz=\sum_{n=1}^{\infty}z_n\sum_{j=1}^{k}h_{j,n}.
\]
At most one tent is nonzero at any point, so the tail after the $N$th
term has supremum norm at most $\sup_{n>N}|z_n|$. Thus the series
converges uniformly. Since $(Hz)(q_{j,n})=z_n$, we have
$\|Hz\|_\infty=\|z\|_\infty$. In particular, $H:c_0\to C([0,1])$ is
a linear isometry.

Let $B_Z$ be the closed unit ball of $Z$. Every point outside $M$ has
a neighborhood meeting only finitely many of the intervals $I_{j,n}$.
On this neighborhood the members of $H(B_Z)$ are linear combinations
of a fixed finite family of tents with coefficients bounded by one.
They are therefore equicontinuous there.

Fix $j$ and a neighborhood $V$ of $t_j$. Choose $N$ so that
$q_{j,n}\in V$ for all $n>N$. The coordinate map
$z\mapsto(z_1,\ldots,z_N)$ has finite rank on the infinite-dimensional
space $Z$. Its kernel therefore contains a unit vector $z$.
As $z\in c_0$, it attains its supremum norm at some coordinate $n>N$.
Hence
\[
   |(Hz)(q_{j,n})-(Hz)(t_j)|=|z_n|=1.
\]
Thus $H(B_Z)$ fails to be equicontinuous at every $t_j$. Since $H$ is
an isometry, $H(B_Z)$ is the unit ball of $H(Z)$. We obtain
$\Omega(H(Z))=M$. Taking $T=H\circ J$ finishes the proof. When
$X\subseteq c_0$ has the inherited norm, we may take $J$ to be the
inclusion, so that $T$ is an isometry.
\end{proof}

For countable spectra, the separable-dual assertion below also
follows from Godefroy's result on norm-separable James boundaries
\cite[Lemma~4]{Godefroy}. Indeed, the restricted point evaluations
have norm-separable image, and their signed norm-one members form a
James boundary. The direct proof also constructs a countable compact
set on which restriction is an isomorphic embedding. This gives the
assertion about copies of $c_0$.

\begin{proposition}\label{prop:dual}
If $X\subset C([0,1])$ is a closed subspace and $\Omega(X)$ is
countable, then $X^*$ is separable. In particular, $X$ contains
no subspace isomorphic to $\ell^1$. Moreover, every
infinite-dimensional closed subspace of $X$ contains a subspace
isomorphic to $c_0$.
\end{proposition}

\begin{proof}
Write $e(t)=\delta_t|_X\in X^*$. Since
\[
\norm{e(s)-e(t)}=\sup_{f\in B_X}|f(s)-f(t)|,
\]
the map $e$ is norm-continuous at every point outside $\Omega(X)$.
Its restriction to $[0,1]\setminus\Omega(X)$ therefore has separable
image. Adding the countable image of $\Omega(X)$ shows that
$e([0,1])$ is norm-separable. Choose a norm-dense sequence $(e(t_j))$
in this image and set
$H=\overline{\operatorname{span}}\{e(t_j):j\ge1\}$.

Fix $x^*\in X^*$. By the Hahn--Banach theorem and the Riesz
representation theorem \cite[Section~4.1, p.~78]{AlbiacKalton},
there exists a finite signed Borel measure $\mu$ on $[0,1]$ such that
$x^*(f)=\int f\,d\mu$ for every $f\in X$.
For $\varepsilon>0$, let
\[
U_j=\{t\in[0,1]:\norm{e(t)-e(t_j)}<\varepsilon\}.
\]
These sets are Borel, since $t\mapsto\norm{e(t)-e(t_j)}$
is a supremum of continuous functions and hence lower semicontinuous.
They cover $[0,1]$. Set $A_j=U_j\setminus\bigcup_{i<j}U_i$.
The series
\[
y^*_{\varepsilon}=\sum_{j\ge1}\mu(A_j)e(t_j)
\]
converges absolutely in $H$, since $\norm{e(t_j)}\le1$ and
$\sum_j|\mu(A_j)|\le|\mu|([0,1])$. Moreover,
\[
\norm{x^*-y^*_{\varepsilon}}
\le\sup_{f\in B_X}\sum_{j\ge1}
       \int_{A_j}|f(t)-f(t_j)|\,d|\mu|(t)
\le\varepsilon|\mu|([0,1]).
\]
It follows that $x^*\in H$, and hence $X^*=H$ is separable.
The assertion about $\ell^1$ follows from the standard quotient
description of subspace duals given by the Hahn--Banach theorem
and the identity $(\ell^1)^*=\ell^\infty$.

To prove the assertion about $c_0$, we construct a countable compact
set $K\subset[0,1]$ such that
\[
   \|f|_K\|_\infty\geq \tfrac12\|f\|_\infty
   \qquad (f\in X).
\]
Begin with the single interval $[0,1]$ at level zero and let $S$ be
initially empty. At each level, consider the intervals from left to
right. For each interval $J=[a,b]$, first put its midpoint
$m=(a+b)/2$ in $S$. If $\operatorname{diam}e(J)\geq 1/2$, put both
halves $[a,m]$ and $[m,b]$ on the list for the next level. If
$\operatorname{diam}e(J)<1/2$, declare $J$ terminal and end the
subdivision of $J$.

For example, if $[0,1]$ is bisected, then at level one we record
the midpoints $1/4$ and $3/4$ and test the two halves separately.
If only $[0,1/2]$ is bisected, the intervals at level two are
$[0,1/4]$ and $[1/4,1/2]$. Continue in this way for as long as
there are intervals to consider, and let $K=\overline{S}$ in $[0,1]$.

Every accumulation point of $S$ belongs to $\Omega(X)$. Indeed, if
distinct midpoints converge to $t$, the lengths of their intervals
tend to zero, since there are only finitely many dyadic intervals at
each level. Their parent intervals also shrink to $t$, and each
parent was bisected because its image under $e$ had diameter at
least $1/2$. This rules out norm continuity of $e$ at $t$.
Hence $K\subset S\cup\Omega(X)$ is countable.

For $f\in X$, choose $t$ with $|f(t)|=\norm{f}_\infty$.
If $t$ lies in a terminal interval $J$ with midpoint $s$, then
\[
  |f(t)-f(s)|\le \norm{e(t)-e(s)}\,\norm{f}_\infty
  \le \tfrac12\norm{f}_\infty.
\]
Otherwise, $t$ belongs to a nested sequence of bisected intervals
whose midpoints converge to $t$, so $t\in K$. In either case,
$\norm{f|_K}_\infty\ge\tfrac12\norm{f}_\infty$. Thus the restriction
map $R:X\to C(K)$ is an isomorphic embedding.

Now let $Y$ be an infinite-dimensional closed subspace of $X$.
Then $R(Y)$ is an infinite-dimensional closed subspace of $C(K)$,
and in particular $K$ is infinite. By the theorem of Bessaga and
Pe{\l}czy\'nski \cite[Proposition~3.6]{Rosenthal2003CK}, every
infinite-dimensional closed subspace of $C(K)$, for countable compact
metric $K$, contains an isomorphic copy of $c_0$. Pulling this copy
back through $R|_Y$ proves the claim.
\end{proof}

\section{A countable compact spectrum from the Schreier family}\label{sec:schreier}

We first compute the oscillation function for the affine extension
of $C(L)$ from a compact set $L\subset[0,1]$. Here $L'$ denotes the
set of accumulation points of $L$. We then choose $L$ so that $C(L)$
fails the weak Banach--Saks property.

Let $L\subset[0,1]$ be a nonempty compact set,
and write $\alpha=\min L$ and $\beta=\max L$. For $g\in C(L)$, define
\begin{equation}\label{eq:extension}
(E_Lg)(t)=
\begin{cases}
g(t),&t\in L,\\[2pt]
\dfrac{b-t}{b-a}g(a)+\dfrac{t-a}{b-a}g(b),
    &t\in(a,b),\ (a,b)\text{ a bounded gap of }L,\\[5pt]
g(\alpha),&t<\alpha,\\
g(\beta),&t>\beta.
\end{cases}
\end{equation}
Here a bounded gap is a connected component $(a,b)$ of
$(\alpha,\beta)\setminus L$; both endpoints belong to $L$.
The standard affine extension construction appears in
\cite[proof of Theorem~1.4.4]{AlbiacKalton}.
The associated projection is discussed in
\cite[Section~4.4, p.~96]{AlbiacKalton}.
We record the resulting properties for later use.

\begin{proposition}[Affine extension]\label{prop:extension}
The operator $E_L:C(L)\to C([0,1])$ is a linear isometry,
and its range $X_L=E_L(C(L))$ is closed. If
$R_L:C([0,1])\to C(L)$ is the restriction map $R_Lf=f|_L$, then
$P_L=E_LR_L$ is a projection of norm one onto $X_L$.
\end{proposition}

\begin{proposition}\label{prop:spectrum}
For every nonempty compact set $L\subset[0,1]$, the space
$X_L=E_L(C(L))$ satisfies
\[
\Gamma_{X_L}=2\one_{L'},
\qquad \Omega(X_L)=L'.
\]
\end{proposition}

\begin{proof}
First let $t\notin L'$. On a bounded gap $(a,b)$, every
$f=E_Lg\in B_{X_L}$ is affine with slope of absolute value at most
$2/(b-a)$, since $\norm{g}_\infty\le1$.
On each outer interval, all extensions are constant.
If $t$ is an isolated point of $L$, there are at most two adjacent
gaps. Their fixed lengths yield finite slope bounds on the
corresponding sides of $t$, while an outer side is constant.
Thus, in each case, there exist a relative neighborhood $V$ of $t$
and a finite constant $M_t$, independent of $f\in B_{X_L}$, such that
\[
|f(s)-f(u)|\le M_t|s-u|\qquad(s,u\in V).
\]
For sufficiently small $d>0$, it follows that
$\sup_{f\in B_{X_L}}\osc_{I(t,d)}f\le2M_td$, and hence
$\Gamma_{X_L}(t)=0$.

Now let $t\in L'$ and fix $d>0$. Choose $s\in L\setminus\{t\}$
with $|s-t|<d$. The function
\[
g(x)=\frac{|x-t|-|x-s|}{|s-t|}\qquad(x\in L)
\]
belongs to $C(L)$, has norm one, and satisfies $g(t)=-1$ and $g(s)=1$.
By Proposition~\ref{prop:extension}, $E_Lg\in B_{X_L}$ and preserves
these values. The supremum in \eqref{eq:def} is therefore at least
two for every $d>0$. It is also at most two, so
$\Gamma_{X_L}(t)=2$.
\end{proof}

A Banach space has the \emph{weak Banach--Saks property} if every
weakly null sequence admits a subsequence whose arithmetic means
converge to zero in norm.

\begin{proposition}\label{prop:c0}
Every Banach space isomorphic to a subspace of $c_0$ has the weak
Banach--Saks property.
\end{proposition}

This follows from \cite[Corollary~2.8]{MousaviMoshtaghioun},
since the weak Banach--Saks property passes to closed subspaces
and is invariant under isomorphisms.

Identify subsets of $\N=\{1,2,\ldots\}$ with their characteristic
functions in $\{0,1\}^{\N}$, and define
\begin{equation}\label{eq:schreier}
\Sch=\{\varnothing\}\cup
\{F\subset\N:0<|F|<\infty,\ |F|\le\min F\}.
\end{equation}
We use the classical Schreier example in the compact-family form
described in \cite[Propositions~4.20--4.21 and their proofs]{Rosenthal2003CK}.

\begin{proposition}[Schreier]\label{prop:schreier}
The family $\Sch$, endowed with the topology inherited from
$\{0,1\}^{\N}$, is countable, compact, and metrizable.
The coordinate functions $u_n(F)=\one_F(n)$ form a normalized weakly
null sequence in $C(\Sch)$, no subsequence of which has arithmetic
means converging to zero in norm. Consequently, $C(\Sch)$ fails the
weak Banach--Saks property and, by Proposition~\ref{prop:c0}, is not
isomorphic to any subspace of $c_0$.
\end{proposition}

Using the standard ternary embedding of the Cantor cube
\cite[Section~1.4]{AlbiacKalton}, set
\begin{equation}\label{eq:K}
\phi(F)=\sum_{n\in F}2\,3^{-n},
\qquad K=\phi(\Sch).
\end{equation}
Then $\phi$ is a homeomorphism from $\Sch$ onto the countable compact
set $K\subset[0,1]$, and the pullback $g\mapsto g\circ\phi$
identifies $C(K)$ linearly and isometrically with $C(\Sch)$.

\begin{theorem}\label{thm:main}
There exist a countable compact set $K\subset[0,1]$ and a closed
subspace $X\subset C([0,1])$ such that $X$ is linearly isometric
to $C(K)$, is the range of a projection of norm one on $C([0,1])$,
and is not isomorphic to any subspace of $c_0$. Moreover,
\[
\Gamma_X(t)=2\one_{K'}(t)\quad(t\in[0,1]),
\qquad
\Omega(X)=K',
\]
and $K'$ is countably infinite.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $K$ as in \eqref{eq:K} and set $X=E_K(C(K))$.
Proposition~\ref{prop:extension} provides the isometry and the
norm-one projection. Since $C(K)$ is linearly isometric to $C(\Sch)$,
Proposition~\ref{prop:schreier} rules out an isomorphic embedding of
$X$ into $c_0$. Proposition~\ref{prop:spectrum} gives
$\Omega(X)=K'$ and the asserted formula for $\Gamma_X$.

The set $K'$ is compact and countable. It is infinite because,
for each $n\ge2$, the distinct points
\[
\phi(\{n,q\})=2\,3^{-n}+2\,3^{-q}\longrightarrow
2\,3^{-n}=\phi(\{n\})\qquad(q\to\infty,\ q>n)
\]
belong to $K$. Thus $2\,3^{-n}\in K'$ for every $n\ge2$,
which completes the proof.
\end{proof}

\section{Realizations with prescribed spectra}\label{sec:realization}

\subsection{Prescribing the isomorphism type}

\begin{theorem}\label{thm:prescribed-oscillating-spectrum}
Let $M\subseteq[0,1]$ be an uncountable meager $F_\sigma$ set.
For every separable infinite-dimensional Banach space $E$ there
exists a linear isomorphism $T$ from $E$ onto a closed subspace
$X\subseteq C([0,1])$ such that $\Omega(X)=M$.
\end{theorem}

\begin{proof}
Write $I=[0,1]$. Since $M$ is an uncountable $F_\sigma$ set, it contains
an uncountable closed subset. The perfect set
theorem yields a Cantor set $K\subseteq M$. Choose increasing closed
nowhere dense sets $F_j$, $j\geq1$, with $K\subseteq F_j$ and
$\bigcup_{j\geq1}F_j=M$. This is possible by taking finite unions of
the original closed sets together with $K$. Put $F_0=K$.

Equip $B_{E^*}$ with the weak-star topology. Since this ball is compact
and metrizable, the Hausdorff--Alexandroff theorem gives a continuous
surjection from $K$ onto it. Extend this map to
$b:I\to B_{E^*}$ by affine interpolation on each bounded gap between
points of $K$ and by constant extension outside $[\min K,\max K]$.
Fix $x\in E$ and define $g_x:K\to\mathbb R$ by $g_x(t)=b(t)(x)$.
Since $b|_K$ is weak-star continuous, $g_x$ is continuous on $K$.
Evaluating the affine interpolation formula for $b$ at $x$ gives
\[
   b(t)(x)=(E_K g_x)(t)\qquad(t\in I),
\]
where $E_K$ is the extension operator from
Proposition~\ref{prop:extension}. Hence $t\mapsto b(t)(x)$ is
continuous on $I$. Since this holds for every $x\in E$, the map $b$
is weak-star continuous on $I$.

On each bounded gap $(a,c)$ of $K$, the map $b$ is affine with
values in the line segment joining $b(a)$ and $b(c)$ in $E^*$.
It is therefore norm continuous on $(a,c)$. On the portions of $I$
outside $[\min K,\max K]$, it is constant. Thus $b$ is norm
continuous at every point of $I\setminus K$.

Finally, since $b|_K$ maps $K$ onto $B_{E^*}$, the Hahn--Banach
theorem gives
\[
   \sup_{t\in K}|b(t)(x)|
   =\sup_{x^*\in B_{E^*}}|x^*(x)|
   =\|x\|\qquad(x\in E).
\]

Choose a dense sequence $(u_k)$ in $E$. By Hahn--Banach there are
norm-one functionals $v_k\in E^*$ vanishing on the span of
$u_1,\ldots,u_k$. Then $v_k\to0$ weak-star. Set $v(0)=0$ and
$v(2^{-k})=v_k$ for $k\geq1$. Interpolate affinely between
successive dyadic points and put $v(r)=v_1$ for $r\in[1/2,1]$.
Then $\|v(r)\|\leq1$ everywhere and $\|v(2^{-k})\|=1$ for every $k$.
The map $v$ is norm continuous on $(0,1]$ and weak-star continuous
at zero, since each scalar interpolation tends to zero there.

Write $d_j(t)=\mathrm{dist}(t,F_j)$, put $a_0=4$ and $a_j=4^{-j}$
for $j\geq1$, and define
\[
  \Phi(t)=b(t)+\sum_{j\geq0}a_j\,v(d_j(t)),
  \qquad (Tx)(t)=\Phi(t)(x).
\]
The series converges uniformly in the dual norm, so $\Phi$ is bounded
and weak-star continuous. Thus $T:E\to C(I)$ is bounded and linear.
All added terms vanish on $K$, so $\|Tx\|_\infty\geq\|x\|$.
In particular $T$ is an isomorphism onto its closed range $X=T(E)$.
Recall that $\Omega(X)$ consists of the points where the unit ball
$B_X$ fails to be equicontinuous. The identity
\[
  \|\Phi(s)-\Phi(t)\|
      =\sup_{x\in B_E}|(Tx)(s)-(Tx)(t)|
\]
together with $B_{T(E)}\subseteq T(B_E)\subseteq\|T\|B_{T(E)}$ shows that
$\Omega(T(E))$ is precisely the set of points where $\Phi$ fails to be
norm continuous.

Fix $t\in I\setminus M$. Since $K\subseteq M$, the map $b$ is norm
continuous at $t$. Moreover, $d_m(t)>0$ for every $m\geq0$, because
$F_m$ is closed and $t\notin F_m$. Since $v$ is norm continuous on
$(0,1]$, each map $s\mapsto v(d_m(s))$ is norm continuous at $t$.
The series defining $\Phi-b$ converges uniformly in norm, so $\Phi$
is norm continuous at $t$.

Now fix $t\in M$, and let $j$ be the least index such that $t\in F_j$.
We first choose points approaching $t$ at which the $j$th summand
has norm exactly $a_j$. For each $i\geq1$, choose $r_i\in I\setminus F_j$
with $|r_i-t|<1/i$. Such a point exists because $F_j$ is nowhere dense.
Since $d_j(r_i)>0$, we may choose an integer $k_i\geq i$ such that
$2^{-k_i}<d_j(r_i)$. The function $d_j$ is continuous and $d_j(t)=0$.
Hence the intermediate value theorem gives a point $s_i$ between $t$
and $r_i$ such that
\[
   d_j(s_i)=2^{-k_i}.
\]
Thus $s_i\to t$ and $\|v(d_j(s_i))\|=\|v(2^{-k_i})\|=1$.

To estimate the contribution of the other terms, set
\[
   P_j(s)=b(s)+\sum_{m=0}^{j-1}a_m v(d_m(s)),
\]
where the sum is empty if $j=0$. Since the sets $F_m$ are increasing,
$t\in F_m$ for every $m\geq j$. Thus $v(d_m(t))=v(0)=0$ for all
$m\geq j$. Applying the triangle inequality and using
$\|v(r)\|\leq1$, we obtain
\begin{align*}
   \|\Phi(s_i)-\Phi(t)\|
   &\geq a_j\|v(d_j(s_i))\|
      -\|P_j(s_i)-P_j(t)\|
      -\sum_{m>j}a_m\|v(d_m(s_i))\| \\
   &\geq a_j-\|P_j(s_i)-P_j(t)\|-\sum_{m>j}a_m.
\end{align*}

If $j\geq1$, the minimality of $j$ gives $t\notin F_m$ for every
$m<j$, in particular $t\notin F_0=K$. Thus $b$ is norm continuous
at $t$, and $d_m(t)>0$ for every $m<j$. It follows that $P_j$ is
norm continuous at $t$. Since $\sum_{m>j}a_m=a_j/3$, we conclude that
\[
   \liminf_{i\to\infty}\|\Phi(s_i)-\Phi(t)\|
   \geq a_j-\frac{a_j}{3}=\frac{2a_j}{3}>0.
\]

If $j=0$, then $P_0=b$. Both $b(s_i)$ and $b(t)$ belong to
$B_{E^*}$, so $\|b(s_i)-b(t)\|\leq2$. Using $a_0=4$ and
$\sum_{m\geq1}a_m=1/3$ in the same estimate gives
\[
   \|\Phi(s_i)-\Phi(t)\|\geq 4-2-\frac13=\frac53
   \qquad(i\geq1).
\]

In both cases $\Phi$ fails to be norm continuous at $t$. Its set of
norm discontinuities is therefore exactly $M$, and hence
$\Omega(T(E))=M$.
\end{proof}

\subsection{Uncomplemented realizations}

Xie's complemented realization theorem \cite[Theorem~1.2]{Xie}
applies to every $F_\sigma$ set. We now construct an uncomplemented
realization for each nonempty such set.

\begin{theorem}
Let $M$ be a nonempty $F_\sigma$ subset of $[0,1]$. There exists a
closed linear subspace $W$ of $C[0,1]$ such that $W$ is
uncomplemented in $C[0,1]$ and $\Omega(W)=M$.
\end{theorem}

\begin{proof}
Fix $t\in M$. For $k=0,1,\ldots$, set
\[
  x_k=t-2^{-k}t, \qquad y_k=t+2^{-k}(1-t).
\]
If $t>0$, the points $x_k$ increase from $0$ to $t$, and the intervals
$[x_k,x_{k+1}]$ cover $[0,t)$. If $t<1$, the points $y_k$ decrease
from $1$ to $t$, and the intervals $[y_{k+1},y_k]$ cover $(t,1]$.
Enumerate the resulting intervals as $I_n=[a_n,b_n]$ and let
$q_n=(a_n+b_n)/2$. Their interiors are pairwise disjoint. Since
$x_k\to t$ and $y_k\to t$, every neighborhood of $t$ contains
all but finitely many of the $I_n$.

For each $n$, the set $M\cap I_n$ is an $F_\sigma$ subset of $I_n$.
If $M\cap I_n\ne\emptyset$, Xie's realization
theorem~\cite[Theorem~1.1]{Xie}, applied after an affine
identification of $I_n$ with $[0,1]$, yields a closed subspace
$E_n\subseteq C(I_n)$ with $\Omega(E_n)=M\cap I_n$.
If $M\cap I_n=\emptyset$, take $E_n=\{0\}$. In either case, set
\[
  F_n=\{f\in E_n : f(a_n)=f(q_n)=f(b_n)=0\}.
\]
Then $F_n$ is closed and has codimension at most three in $E_n$.
In particular, $\Omega(F_n)=\Omega(E_n)$.

Given $f_n\in F_n$ with $\|f_n\|_\infty\to0$, define $f$ on $[0,1]$
by $f|_{I_n}=f_n$ and $f(t)=0$. The pieces agree at shared endpoints,
and the decay of their norms ensures continuity at $t$. Since
$\|f\|_\infty=\sup_n\|f_n\|_\infty$, the space $F$ of all such
functions is isometric to the $c_0$-sum of the $F_n$ and hence is
closed. Each $s\ne t$ has a neighborhood meeting only the one or two
intervals that contain $s$. On each such $I_n$, the restrictions of
the unit ball of $F$ form the entire unit ball of $F_n$, since each
member of $F_n$ extends by zero. Thus the unit ball of $F$ is
equicontinuous at $s$ precisely when the unit ball of each of those
$F_n$ is equicontinuous at $s$ relative to $I_n$. Consequently,
\[
  \Omega(F)\setminus\{t\}=M\setminus\{t\}.
\]

Choose a closed subspace $Z$ of $c_0$ that is uncomplemented in $c_0$.
Such a subspace exists by the theorem of Lindenstrauss and Tzafriri,
since $c_0$ is nonreflexive and hence cannot be isomorphic to a Hilbert
space. Let $h_n$ be the
tent function that vanishes outside $I_n$, takes the values $0,1,0$
at $a_n,q_n,b_n$, respectively, and is affine on each half of $I_n$.
Define $H:c_0\to C[0,1]$ and $S:C[0,1]\to c_0$ by
\[
  Hx=\sum_{n=1}^{\infty}x_n h_n,
  \qquad
  Sf=\bigl(f(q_n)-f(t)\bigr)_{n\ge1}.
\]
At most one tent function is nonzero at any point. Since $x_n\to0$,
the series converges uniformly and $\|Hx\|_\infty=\|x\|_\infty$.
Since $q_n\to t$, the operator $S$ takes values in $c_0$, and
$\|S\|\le2$. By construction, $SH=\mathrm{id}_{c_0}$ and $S|_F=0$.

Set $W=F+H(Z)$. Suppose $f_k+Hz_k\to w$ with $f_k\in F$ and
$z_k\in Z$. Applying $S$ gives $z_k\to Sw\in Z$. It follows that
$f_k\to w-HSw\in F$, so $W$ is closed. For $w\in W$, the components
$HSw\in H(Z)$ and $w-HSw\in F$ depend continuously on $w$.
Near each $s\ne t$, only finitely many tent functions can be nonzero.
The restrictions of the unit ball of $H(Z)$ to that neighborhood
therefore form a bounded subset of a finite-dimensional space of
continuous functions and are equicontinuous at $s$. Together with
$F\subseteq W$, the bounded component projections give
\[
  \Omega(W)\setminus\{t\}=\Omega(F)\setminus\{t\}.
\]

To see that $t\in\Omega(W)$, fix $N$. Since $Z$ is infinite-dimensional,
it contains a unit vector $z$ whose first $N$ coordinates vanish.
A nonzero sequence in $c_0$ attains its supremum norm, so $|z_n|=1$
for some $n>N$. Then $Hz$ lies in the unit ball of $W$ and
\[
  |(Hz)(q_n)-(Hz)(t)|=1.
\]
As $N$ can be taken arbitrarily large and $q_n\to t$, the unit ball
of $W$ fails to be equicontinuous at $t$. Since $t\in M$, this proves
$\Omega(W)=M$.

Finally, suppose there were a bounded projection $P:C[0,1]\to W$.
Then $SPH$ would be a bounded operator on $c_0$ with range contained
in $S(W)=Z$. For every $z\in Z$ we have $Hz\in W$, so $SPHz=SHz=z$.
Thus $SPH$ would be a bounded projection of $c_0$ onto $Z$,
contradicting the choice of $Z$.
\end{proof}

\section{When spectra force nonisomorphism}\label{sec:pairs}

Proposition~\ref{prop:dual} gives one condition on the spectrum
under which the dual is separable. Baire category gives a condition
under which the dual is nonseparable.

\begin{theorem}\label{thm:nonmeager-spectrum}
Let $X$ be a closed linear subspace of $C([0,1])$ and let
$M=\Omega(X)$ be its oscillating spectrum. If $M$ is nonmeager
in $[0,1]$, then $X^*$ is nonseparable in the norm topology.
\end{theorem}

\begin{proof}
We prove the contrapositive. Suppose that $X^*$ is norm separable
and choose a norm-dense sequence $(u_n)_{n\ge1}$ in $X^*$.
For $t\in[0,1]$, let $e(t)=\delta_t|_X$. Since
\[
  \|e(s)-e(t)\|=\sup_{f\in B_X}|f(s)-f(t)|,
\]
the unit ball $B_X$ is equicontinuous at $t$ exactly when $e$ is
norm continuous at $t$. Thus $\Omega(X)$ is the set of norm
discontinuities of $e$.

For integers $m,n\ge1$, set
\[
  F_{m,n}=\{t\in[0,1]:\|e(t)-u_n\|\le 2^{-m}\}.
\]
Each $F_{m,n}$ is closed: it is the intersection, over $f\in B_X$,
of the closed sets $\{t:|f(t)-u_n(f)|\le 2^{-m}\}$.
For each fixed $m$, the sets $F_{m,n}$ cover $[0,1]$ by density
of $(u_n)$. Their boundaries, taken relative to $[0,1]$, are nowhere
dense because the sets are closed. Hence
\[
  D=\bigcup_{m,n\ge1}\partial F_{m,n}
\]
is meager in $[0,1]$.

Fix $t\notin D$ and $\varepsilon>0$. Choose $m$ with
$2^{1-m}<\varepsilon$ and then $n$ with $t\in F_{m,n}$.
As $t\notin\partial F_{m,n}$, some relative neighborhood $U$ of $t$
is contained in $F_{m,n}$. For every $s\in U$,
\[
  \|e(s)-e(t)\|
  \le \|e(s)-u_n\|+\|u_n-e(t)\|
  \le 2^{1-m}<\varepsilon.
\]
Thus $e$ is norm continuous at $t$. It follows that
$\Omega(X)\subseteq D$, so $\Omega(X)$ is meager.
\end{proof}

Together with the realization theorems, these two implications give
the following answer to \cite[Question~4.9]{EGS} for nonempty spectra.

\begin{theorem}\label{thm:spectra-forcing-nonisomorphism}
Let $A$ and $B$ be nonempty $F_\sigma$ subsets of $[0,1]$.
The following assertions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] For every pair of closed subspaces
  $X,Y\subseteq C([0,1])$ with $\Omega(X)=A$ and $\Omega(Y)=B$,
  the spaces $X$ and $Y$ are not isomorphic.
\item[\textup{(ii)}] One of $A$ and $B$ is countable and the other
  is nonmeager in $[0,1]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose that \textup{(ii)} holds and, by symmetry, that $A$ is
countable and $B$ is nonmeager. For any $X$ and $Y$ as in
\textup{(i)}, Proposition~\ref{prop:dual} gives that $X^*$ is
separable, whereas Theorem~\ref{thm:nonmeager-spectrum} gives that
$Y^*$ is nonseparable. An isomorphism between $X$ and $Y$ would
induce an isomorphism between their duals. This proves \textup{(i)}.

For the converse, we show that every nonempty meager $F_\sigma$ set
is the spectrum of a copy of $c_0$, and that every uncountable
$F_\sigma$ set is the spectrum of a copy of $C([0,1])$.

If $M$ is uncountable, meager, and $F_\sigma$, both realizations
follow from Theorem~\ref{thm:prescribed-oscillating-spectrum}, applied
first to $c_0$ and then to $C([0,1])$. If $M$ is nonempty and finite,
Theorem~\ref{thm:prescribed-finite-oscillating-spectrum} gives the
required copy of $c_0$.

Now let $M=\{t_j:j\geq1\}$ be countably infinite, with the points
listed without repetition. For each $j$, use the singleton tent
isometry $H_j:c_0\to C([0,1])$ from the proof of
Theorem~\ref{thm:prescribed-finite-oscillating-spectrum}. Thus
$H_j(B_{c_0})$ is equicontinuous away from $t_j$. If $e_n$ is the
$n$th unit vector of $c_0$ and $q_{j,n}$ is the midpoint of its
tent, then $q_{j,n}\to t_j$ and
\[
   (H_je_n)(q_{j,n})=1,\qquad (H_je_n)(t_j)=0.
\]
Set $a_j=4^{1-j}$ and $T=\sum_{j\geq1}a_jH_j$. The series converges
in operator norm. Since $H_1$ is an isometry and
$\sum_{j>1}a_j=1/3$, we have
\[
   \tfrac23\|x\|_\infty\leq\|Tx\|_\infty
      \leq\tfrac43\|x\|_\infty \qquad (x\in c_0).
\]
In particular, $T$ is an isomorphic embedding, and $T(B_{c_0})$
and the unit ball of $T(c_0)$ are equicontinuous at the same points.

At each $t\notin M$, the images of $B_{c_0}$ under the partial sums
are equicontinuous at $t$. Operator norm convergence gives the same
property for $T(B_{c_0})$. At $t_j$, the terms with index $i<j$ are
equicontinuous on the unit ball at $t_j$, and each term with $i>j$
contributes at most $2a_i$ to the absolute difference between the
values at $q_{j,n}$ and $t_j$. Testing on $e_n$ therefore gives
\[
   \liminf_{n\to\infty}
   |(Te_n)(q_{j,n})-(Te_n)(t_j)|
   \geq a_j-2\sum_{i>j}a_i=\tfrac13a_j>0.
\]
Hence $\Omega(T(c_0))=M$.

Finally, suppose that $M$ is nonmeager and $F_\sigma$. By Xie's
complemented realization theorem~\cite[Theorem~1.2]{Xie}, there
is a complemented subspace $Z$ of $C([0,1])$ with $\Omega(Z)=M$.
Theorem~\ref{thm:nonmeager-spectrum} yields that $Z^*$ is
nonseparable. Rosenthal's theorem~\cite[Theorem~5.3]{Rosenthal2003CK}
then gives $Z\cong C([0,1])$.

If \textup{(ii)} fails, then either both $A$ and $B$ are meager or
both are uncountable, since countable subsets of $[0,1]$ are meager.
In the first case choose copies of $c_0$ with spectra $A$ and $B$.
In the second case choose copies of $C([0,1])$ with those spectra.
In either case the two spaces are isomorphic, so \textup{(i)} fails.
\end{proof}

\section*{Acknowledgments}
The author used OpenAI's GPT-6 Astra to assist with mathematical exploration,
the development and checking of proofs, and the presentation of arguments. The author takes full responsibility for the mathematical content and any
remaining errors.

\end{document}